\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{cite}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\hypersetup{pdftitle={The Kopotun Subpermanent Transform Inequality}, pdfauthor={Yair Lavi}}
\title{The Kopotun Subpermanent Transform Inequality}
\author{Yair Lavi}
\date{11 October 2026}
\begin{document}
\maketitle

\begin{abstract}
We prove the subpermanent transform inequality conjectured by
Kopotun in 1996: for every doubly stochastic
matrix $A$ of order $n\ge2$ and every $2\le k\le n$,

\[
\sigma_k(A)\ge
\sigma_k\!\left(\frac{nJ_n+A}{n+1}\right).
\]

Here $\sigma_k$ is the sum of all subpermanents of order $k$, and $J_n$ has
every entry $1/n$. Equality holds exactly at $A=J_n$.
\end{abstract}

\noindent\textbf{Keywords.} Permanent; subpermanent sum; doubly stochastic matrix; matrix inequality.

\noindent\textbf{2020 Mathematics Subject Classification.} 15A15, 05A20, 15B51.

\section{Introduction and main results}

For a positive integer $r$, write $[r]=\{1,\ldots,r\}$ and let $S_r$ be
the set of permutations of $[r]$. The permanent of an $r\times r$ matrix
$D=(d_{ij})$ is
\[
\operatorname{per}D=\sum_{\pi\in S_r}\prod_{i=1}^r d_{i,\pi(i)}.
\tag{1.1}
\]
If $D$ is an $n\times n$ matrix and $S,T\subseteq[n]$ have the same
cardinality, let $D[S,T]$ be the submatrix with those rows and columns,
listed in increasing order. For $1\le k\le n$, define
\[
\sigma_k(D)=
\sum_{\substack{S,T\subseteq[n]\\ |S|=|T|=k}}
\operatorname{per}D[S,T],
\qquad \sigma_0(D)=1.
\tag{1.2}
\]
Thus $\sigma_n(D)=\operatorname{per}D$.

A real matrix is \textbf{doubly stochastic} if its entries are nonnegative and
every row and column sums to one. Denote the set of these $n\times n$
matrices by $\Omega_n$. Throughout, $n\ge2$, $\mathbf1$ is the all-ones
column vector, and
\[
J_n=\frac1n\mathbf1\mathbf1^{\mathsf T},
\qquad
\tau_n(A)=\frac{nJ_n+A}{n+1}
=J_n+\frac{A-J_n}{n+1}.
\tag{1.3}
\]
The map $\tau_n$ takes $\Omega_n$ into itself, since it is a convex
combination of $J_n$ and $A$.

Kopotun proposed the inequality
$\sigma_k(\tau_n(A))\le\sigma_k(A)$ for every $A\in\Omega_n$ and
$2\le k\le n$ in 1996 \cite[Conjecture~2, p.~167]{ref1}. Since
$\sigma_n=\operatorname{per}$, the case $k=n$ is Wang's permanent
conjecture \cite{ref6}, as Kopotun notes \cite[Remark~1, p.~167]{ref1}:
\[
\operatorname{per}A\ge
\operatorname{per}\!\left(\frac{nJ_n+A}{n+1}\right).
\]
We recently proved this permanent case \cite{ref5}. Kopotun also recorded the
subpermanent inequality for every $2\le k\le4$ and every order $n\ge k$
\cite[Remark~1]{ref1}, with the endpoint cases $(n,k)=(3,3)$ and $(4,4)$ due to
Wang \cite{ref6} and Chang \cite{ref7}, respectively. Kopotun observed \cite[Remark~1]{ref1}
that the transform conjecture follows from the stronger Holens--{\DJ}okovi\'c
conjecture; Wanless later disproved the latter \cite{ref8}. His paper studies
stronger convexity and monotonicity questions as well; the assertion
proved here is the specified transform comparison.

\begin{theorem}
For every integer $n\ge2$, every $A\in\Omega_n$, and
every integer $k$ with $2\le k\le n$,
\[
\sigma_k(A)\ge\sigma_k(\tau_n(A)).
\tag{1.4}
\]
Equality holds if and only if $A=J_n$.

\end{theorem}

We prove the theorem by comparing a quantitative lower bound for
$\sigma_k(A)$ with an upper bound for $\sigma_k(\tau_n(A))$. To state
these bounds, define the Frobenius norm by
$\|X\|_F^2=\sum_{i,j}x_{ij}^2$ for $X=(x_{ij})$, and put
\[
\begin{aligned}
S_{n,k}&=k!\binom nk^2n^{-k}=\sigma_k(J_n),\\
\alpha_{n,k}&=\frac{k(k-1)}{n(n-1)},\qquad
\Delta_{n,k}(A)=\alpha_{n,k}\|A-J_n\|_F^2,\\
C_n&=\frac7{12n^2},\\
b_n&=\frac{1}{n-1}\left[\left(\frac{n}{n+1}\right)^n
\sum_{r=0}^n\frac{1}{r!}-1\right].
\end{aligned}
\tag{1.5}
\]
The expression for $b_n$ comes from evaluating the permanent at the
transform of the identity matrix; see (6.5)--(6.6).
\begin{theorem}
For every $n\ge2$, $A\in\Omega_n$, and $2\le k\le n$,
\[
\frac{\sigma_k(A)}{S_{n,k}}
\ge \exp\!\bigl(C_n\Delta_{n,k}(A)\bigr),
\qquad
\frac{\sigma_k(\tau_n(A))}{S_{n,k}}
\le1+b_n\Delta_{n,k}(A).
\tag{1.6}
\]
Moreover, $0<b_n<C_n$ for every $n\ge2$.

\end{theorem}

Friedland proved the lower bound $\sigma_k(A)\ge S_{n,k}$ \cite{ref9}. The first
estimate of Theorem 1.2 is a quantitative strengthening of that bound.

In particular, if
$D_{n,k}(A)=\sigma_k(A)-\sigma_k(\tau_n(A))$ and
$\Delta=\Delta_{n,k}(A)$, then
\[
\begin{aligned}
D_{n,k}(A)
&\ge S_{n,k}\bigl(e^{C_n\Delta}-1-b_n\Delta\bigr)\\
&\ge S_{n,k}(C_n-b_n)\alpha_{n,k}\|A-J_n\|_F^2.
\end{aligned}
\tag{1.7}
\]
All constants are explicit; they are not asserted to be optimal.

The main step in the lower bound is to represent $\sigma_k(A)$ as a
coefficient of a polynomial of degree $n$. Gurvits's coefficient bound
\cite{ref2} then applies. Its one-variable proof also gives a gain when the roots
are unequal. The difficulty is that these roots change when the other
variables change. For $k<n$, the polynomial contains $n-k$ uniform
linear factors; the arithmetic-geometric mean inequality for those
factors controls this movement and preserves enough of the gain. At
$k=n$, a direct one-column estimate supplies the lower bound.

Section 2 gives the coefficient inequality and its scalar refinement.
Sections 3 and 4 prove the lower estimate in (1.6). Section 5 states
the centered subpermanent estimate used for the upper bound and verifies
its hypotheses. Section 6 derives that bound, separates the constants,
and completes the equality argument. The proof is analytic and does not
depend on finite computation.

\section{Coefficients and capacity}

A polynomial $p\in\mathbb R[z_1,\ldots,z_r]$ is \textbf{real stable} if it is
zero or
\[
p(\zeta_1,\ldots,\zeta_r)\ne0
\quad\text{whenever}\quad
\operatorname{Im}\zeta_i>0\quad(1\le i\le r).
\]
It is \textbf{homogeneous of degree $r$} if each monomial with a nonzero
coefficient has total degree $r$. For a homogeneous polynomial of degree
$r$ in $r$ variables with nonnegative coefficients, define its capacity
by
\[
\operatorname{Cap}(p)=
\inf_{z_1,\ldots,z_r>0}\frac{p(z_1,\ldots,z_r)}{z_1\cdots z_r}.
\tag{2.1}
\]
The notation $[z_1\cdots z_r]p$ means the coefficient of that monomial.
For integers $r\ge2$, put
\[
g(r)=\left(\frac{r-1}{r}\right)^{r-1},
\qquad g(1)=1,\qquad \gamma_r=\frac{r!}{r^r}.
\tag{2.2}
\]
We use the following consequence of Gurvits's theorem \cite[Theorem~2.4 and Corollary~2.5]{ref2}. Gurvits uses the condition $\operatorname{Re}z_i>0$;
for a homogeneous polynomial of degree $r$, $p(iz)=i^rp(z)$, so that
convention is equivalent to the upper-half-plane convention used here.
We include the capacity induction and the stability facts it requires.

\begin{proposition}[Gurvits]
If $p$ is real stable, homogeneous of
degree $r$ in $r$ variables, and has nonnegative coefficients, then
\[
[z_1\cdots z_r]p\ge\gamma_r\operatorname{Cap}(p).
\tag{2.3}
\]
\end{proposition}

\begin{proof}
Differentiation and specialization of a variable at a real
number preserve real stability, allowing the zero polynomial. For
specialization, approach the real value from the upper half-plane and
apply Hurwitz's theorem on locally uniform limits of nonvanishing
holomorphic functions.

For differentiation, suppose the degree in the last variable is
$d\ge1$. Its leading coefficient, as a polynomial in the other variables,
does not vanish when those variables have positive imaginary parts:
it is the nonzero locally uniform limit of
$p(\zeta_1,\ldots,\zeta_{r-1},it)/(it)^d$ as $t\to\infty$.
For each such choice of the other variables, the resulting polynomial
in the last variable has degree $d$ and all its roots in the closed
lower half-plane. Gauss--Lucas gives the same root location for its
derivative. Thus the partial derivative is stable. If $d=0$, the
partial derivative is zero.

Let $h$ be a nonzero one-variable polynomial of degree at most $r$,
with nonnegative coefficients and all roots real and nonpositive.
We first establish
\[
h'(0)\ge g(r)\inf_{t>0}\frac{h(t)}t.
\tag{2.4}
\]
When $h(0)>0$, write
$h(t)=h(0)\prod_{i=1}^r(1+c_it)$, with $c_i\ge0$, padding with zeros
if necessary. If $u=\sum_i c_i>0$ and $r\ge2$, the arithmetic-geometric
mean inequality gives
$h(t)\le h(0)(1+ut/r)^r$. Evaluating this upper bound divided by $t$
at $t=r/[u(r-1)]$ gives (2.4), since $h'(0)=h(0)u$.
If $u=0$, the infimum is zero. For $r=1$, the assertion is the identity
for a linear polynomial. When $h(0)=0$, nonnegative coefficients give
$\inf_{t>0}h(t)/t=h'(0)$, so (2.4) again holds.

Fix positive $z_1,\ldots,z_{r-1}$ and apply (2.4) to
$h(t)=p(z_1,\ldots,z_{r-1},t)$. Real specialization makes this slice
stable; its real coefficients then force all roots to be real, and
nonnegative coefficients exclude positive roots. For
\[
q(z_1,\ldots,z_{r-1})
=\left.\frac{\partial p}{\partial z_r}\right|_{z_r=0},
\]
the definition of capacity gives
$q(z)\ge g(r)\operatorname{Cap}(p)\prod_{i<r}z_i$, and hence
$\operatorname{Cap}(q)\ge g(r)\operatorname{Cap}(p)$.
The closure facts permit iteration until the coefficient is reached.
The product of the factors is
$\prod_{s=2}^r g(s)=\gamma_r$. If a zero polynomial occurs, the preceding
capacity bound forces zero capacity, and the conclusion remains valid.
This proves (2.3).
\end{proof}

The next lemma refines the scalar step. For a vector $v=(v_i)$, write
$\|v\|_2^2=\sum_i v_i^2$.

\begin{lemma}
Let $h(t)$ be a polynomial of degree $n\ge2$ with positive
coefficients and only real negative roots. The function $h(t)/t$ has a unique minimizer
$t_*>0$. Write
\[
h(t)=h(0)\prod_{i=1}^n(1+t/\lambda_i),
\qquad
p_i=\frac{t_*}{t_*+\lambda_i},
\qquad
d=\sum_i p_i^2-\frac1n,
\tag{2.5}
\]
where $\lambda_i>0$. Then $\sum_i p_i=1$, $d\ge0$, and
\[
h'(0)\ge g(n)\frac{h(t_*)}{t_*}
\exp\!\left[\left(\frac12+\frac1{3n}\right)d+\frac{d^2}{6}\right].
\tag{2.6}
\]
\end{lemma}

\begin{proof}
The derivative of $\log(h(t)/t)$ with respect to $\log t$ is
$\sum_i t/(t+\lambda_i)-1$. It is strictly increasing from $-1$ to
$n-1$, and therefore has exactly one zero. This proves the minimizer
claim and $\sum_i p_i=1$.

Put $C_h=h(t_*)/t_*$. Factorization and weighted arithmetic-geometric
mean, with weights $p_i$, give
\[
\frac{h'(0)}{C_h}
=\sum_i p_i\prod_{\ell\ne i}(1-p_\ell)
\ge\prod_i(1-p_i)^{1-p_i}.
\tag{2.7}
\]
For $0\le u<1$, define $f(u)=(1-u)\log(1-u)$, with the continuous
value $f(1)=0$. Its expansion is
\[
f(u)=-u+\sum_{\ell=2}^{\infty}\frac{u^\ell}{\ell(\ell-1)}.
\tag{2.8}
\]
For each $\ell\ge2$, convexity gives
$\sum_i p_i^\ell\ge n^{1-\ell}$. In addition, Cauchy--Schwarz gives
$\sum_i p_i^3\ge(\sum_i p_i^2)^2$. Thus
\[
\begin{aligned}
\sum_i f(p_i)-nf(1/n)
&\ge\frac d2+\frac16\left(\sum_i p_i^3-\frac1{n^2}\right)\\
&\ge\left(\frac12+\frac1{3n}\right)d+\frac{d^2}{6}.
\end{aligned}
\tag{2.9}
\]
Since $nf(1/n)=\log g(n)$, (2.7)--(2.9) prove (2.6).
\end{proof}

\section{A polynomial for subpermanent sums}

We initially assume $A=(a_{ij})\in\Omega_n$ has strictly positive
entries. For $y=(y_1,\ldots,y_n)$, define the elementary symmetric
polynomial
\[
e_k(y)=\sum_{\substack{S\subseteq[n]\\ |S|=k}}\prod_{i\in S}y_i.
\]
Put $m=n-k$, $X=A-J_n$, and define
\[
P(z)=\frac{e_k(Az)}{\binom nk}
\left(\frac{z_1+\cdots+z_n}{n}\right)^m.
\tag{3.1}
\]
Friedland and Gurvits used the degree-$n$ polynomial
$e_k(Az)((z_1+\cdots+z_n)/n)^{n-k}$ to derive the subpermanent lower
bound \cite[Proposition~2.5, proof of Theorem~3.1, and Corollary~3.2]{ref10}.
Our $P$ is their polynomial normalized by $\binom nk$.
The additional $m$ linear factors raise the degree from $k$ to $n$
without changing the normalization at $\mathbf1$. They will also control
the loss incurred when a slice is optimized.

\subsection{Stability, capacity, and normalization}

The polynomial $P$ is homogeneous of degree $n$ and has a positive
coefficient for every monomial of that degree. To see stability, consider
$\prod_{i=1}^n(y+(Az)_i)$. If $y$ and all $z_j$ have positive
imaginary parts, so does every linear factor. Differentiating $n-k$
times in $y$ and then setting $y=0$ gives $(n-k)!\,e_k(Az)$.
Proposition 2.1's closure facts therefore show that $e_k(Az)$ is stable.
The same differentiation argument with independent arguments shows
that $e_k$ itself is stable. The uniform linear factor in (3.1) is
stable too.

For $z>0$, arithmetic-geometric mean over the $\binom nk$ subset
products gives
\[
\frac{e_k(Az)}{\binom nk}
\ge\left(\prod_i(Az)_i\right)^{k/n}
\ge\left(\prod_j z_j\right)^{k/n}.
\tag{3.2}
\]
In the second inequality, apply weighted arithmetic-geometric mean to
each row, then use the column sums. Applying ordinary
arithmetic-geometric mean to the uniform factor proves
$P(z)\ge\prod_jz_j$. Write $\nabla P$ for the vector of first partial
derivatives, and $\nabla^2\log P$ for the Hessian, the matrix of second
partial derivatives of $\log P$. Since $P(\mathbf1)=1$, we have
\[
\operatorname{Cap}(P)=1,\qquad
P(\mathbf1)=1,\qquad \nabla P(\mathbf1)=\mathbf1.
\tag{3.3}
\]
For the gradient identity, each derivative of $e_k$ at $\mathbf1$ is
$\binom{n-1}{k-1}$; composition with $A$ uses its column sums, giving
$k/n$ in each coordinate. The uniform factor contributes $m/n$.

Expanding the coefficient of $z_1\cdots z_n$ gives
\[
[z_1\cdots z_n]P
=\frac{m!}{n^m\binom nk}\sigma_k(A)
=\gamma_n\frac{\sigma_k(A)}{S_{n,k}}.
\tag{3.4}
\]
Indeed, $e_k(Az)$ contributes each permanent with $k$ distinct columns,
and the other $m$ distinct columns must each occur once in the uniform
factor. Their coefficient is $m!/n^m$.

Write $I_n$ for the $n\times n$ identity matrix. We also need the
second derivatives. The Hessian of $\log e_k$ at
$\mathbf1$ is
\[
-\alpha_{n,k}I_n+
\left(\alpha_{n,k}-\frac{k^2}{n^2}\right)
\mathbf1\mathbf1^{\mathsf T},
\]
because its first derivatives, divided by $e_k(\mathbf1)$, equal
$k/n$, its pure second derivatives vanish, and its mixed second
derivatives, divided by $e_k(\mathbf1)$, equal $\alpha_{n,k}$.
Using $A^{\mathsf T}A=J_n+X^{\mathsf T}X$ and including the uniform
factor yields
\[
\nabla^2\log P(\mathbf1)
=-J_n-\alpha_{n,k}X^{\mathsf T}X.
\tag{3.5}
\]
\subsection{Optimized slices}

Fix a column index $j$ and positive coordinates
$x=(x_h)_{h\ne j}$. Let
\[
h_x(t)=P(z),\qquad z_j=t,\quad z_h=x_h\ (h\ne j).
\]
The slice has degree $n$, positive coefficients, and only real negative
roots. Write these roots as $-\lambda_i(x)$, and let $t_*(x)$ be its
minimizer from Lemma 2.2. Define
\[
\begin{aligned}
p_i(x)&=\frac{t_*(x)}{t_*(x)+\lambda_i(x)},\\
d_j(x)&=\sum_i p_i(x)^2-\frac1n,\\
F_j(x)&=\log\frac{h_x(t_*(x))}
{t_*(x)\prod_{h\ne j}x_h},\\
M_j&=\inf_{x>0}\left(F_j(x)+\frac12d_j(x)\right).
\end{aligned}
\tag{3.6}
\]
The vector $p(x)$ is a probability vector, meaning that its coordinates
are nonnegative and sum to one. Also $F_j(x)\ge0$ by (3.3). When every
$x_h=1$, (3.3) makes $t_*=1$. Write $p^0=p(\mathbf1)$ and
$d_0=d_j(\mathbf1)$, suppressing their dependence on the fixed column
$j$. Differentiating the logarithm of the factorization
of $h_x$ and using (3.5) gives
\[
d_j(\mathbf1)=\|p^0-\mathbf1/n\|_2^2
=\alpha_{n,k}\|X_{:j}\|_2^2,\qquad
\sum_jd_j(\mathbf1)=\Delta_{n,k}(A).
\tag{3.7}
\]
The notation $X_{:j}$ denotes column $j$. Any probability vector
satisfies $\sum_i(p_i^0)^2\le1$, so $0\le d_0\le1-1/n$.

For $q_j=\left.\partial P/\partial z_j\right|_{z_j=0}$, Lemma 2.2
and (3.6) imply, pointwise in $x$,
\[
q_j(x)\ge g(n)\left(\prod_{h\ne j}x_h\right)
\exp\!\left(F_j(x)+\frac12d_j(x)\right).
\]
Thus $\operatorname{Cap}(q_j)\ge g(n)e^{M_j}$. The polynomial $q_j$
is stable, homogeneous of degree $n-1$ in $n-1$ variables, and has
nonnegative coefficients. Proposition 2.1 applies, and
$\gamma_{n-1}g(n)=\gamma_n$. Its coefficient is the one in (3.4).
Consequently
\[
\frac{\sigma_k(A)}{S_{n,k}}\ge
\exp\!\left(\max_{1\le j\le n}M_j\right).
\tag{3.8}
\]
Our task is now to bound the infimum $M_j$ in terms of the value $d_0$
at $\mathbf1$. Evaluating (3.6) at $\mathbf1$ would give an upper bound
on $M_j$; a lower bound requires control at every positive $x$.

\subsection{Movement of the roots}

Assume $k<n$, so $m\ge1$ and $n\ge3$. For the fixed column $j$, put
\[
a_i=a_{ij},\qquad
b_i=\sum_{h\ne j}a_{ih}x_h,\qquad b_i^0=1-a_i,
\]
and
\[
u=\min_{h\ne j}x_h,\qquad
v=\max_{h\ne j}x_h,\qquad R=\log(v/u).
\tag{3.9}
\]
Then $ub^0\le b\le vb^0$ coordinatewise.

\begin{lemma}
Let $a,b\in(0,\infty)^n$. Viewed as a polynomial in $t$,
$e_k(b+at)$ has $k$ real roots, counted with multiplicity. List them in
nondecreasing order. Each listed root is nonincreasing in every coordinate
of $b$, and multiplying $b$ by $c>0$ multiplies every root by $c$.

\end{lemma}

\begin{proof}
Let $\mathbf e_i$ denote the $i$-th standard basis vector.
Fix $b$ and increase one coordinate $b_i$ by $s$. Since
$e_k$ has degree at most one in each coordinate, the resulting polynomial
has the form $H(t)+sL(t)$, with $\deg H=k$ and $\deg L\le k-1$.
It is stable in the two variables $t,s$, because
$e_k(b+at+s\mathbf e_i)$ is stable: for positive imaginary parts of $t,s$,
every argument of $e_k$ has positive imaginary part.

For $\operatorname{Im}t>0$, $H(t)\ne0$. Because $H$ has real coefficients,
its nonreal zeros occur in conjugate pairs. Since $H$ has no zero in the
open upper half-plane, all its zeros are real. If $L(t)\ne0$, the root
$s=-H(t)/L(t)$ cannot lie in the upper half-plane. It follows that
$\operatorname{Im}(L(t)/H(t))\le0$, also when $L(t)=0$.
The real rational function $L/H$ tends to zero at infinity. After
cancellation, its poles are real and simple, and its residues are
nonnegative. To verify this last assertion directly, expand at a real
pole: a pole of order at least two changes the sign of the imaginary
part on small upper semicircles, whereas a simple pole
$\rho/(t-r)$ has nonpositive imaginary part there precisely when
$\rho\ge0$.

Let the remaining poles be $r_\ell$, with residues $\rho_\ell>0$,
and put $w_\ell=\sqrt{\rho_\ell}$. The determinant identity
\[
\det\!\left(tI-\operatorname{diag}(r_\ell)+sww^{\mathsf T}\right)
=\prod_\ell(t-r_\ell)
\left(1+s\sum_\ell\frac{\rho_\ell}{t-r_\ell}\right)
\tag{3.10}
\]
shows that the moving roots are the eigenvalues of
$\operatorname{diag}(r_\ell)-sww^{\mathsf T}$. The cancelled factors
give constant roots. The variational characterization of ordered
eigenvalues shows that subtracting $sww^{\mathsf T}$ makes every
ordered eigenvalue nonincreasing for $s\ge0$, since
$y^{\mathsf T}ww^{\mathsf T}y=(w^{\mathsf T}y)^2\ge0$.
Adding the constant roots preserves this ordering conclusion, including
multiple roots. Finally,
$e_k(cb+at)=c^k e_k(b+a(t/c))$ proves the scaling assertion.
\end{proof}

Pair the $k$ roots of the $e_k$ factor with their ordered counterparts
at $x=\mathbf1$. Lemma 3.1 and the coordinate bounds on $b$ give
\[
u\lambda_i^0\le\lambda_i(x)\le v\lambda_i^0.
\tag{3.11}
\]
Each of the $m$ uniform factors has root magnitude
$\sum_{h\ne j}x_h$, compared with $n-1$ at $\mathbf1$, so (3.11)
also holds for those roots. We pair these factors separately; no
ordering of the combined list is needed.

Abbreviate $p=p(x)$, $d=d_j(x)$, $F=F_j(x)$ and $t=t_*(x)$.
The quantities
\[
\delta_i=\log\frac{p_i^0/(1-p_i^0)}{p_i/(1-p_i)}
=\log\frac{\lambda_i(x)}{t\lambda_i^0}
\]
lie in an interval of length $R$. Since $p$ and $p^0$ both sum to one,
$\min_i\delta_i\le0\le\max_i\delta_i$. The identity
$p_i^0=e^{\delta_i}p_i/(1-p_i+e^{\delta_i}p_i)$ shows that
$\log(p_i^0/p_i)$ lies between $0$ and $\delta_i$, regardless of its
sign. Thus, with $r_i=p_i^0/p_i$,
\[
\frac{\max_i r_i}{\min_i r_i}\le e^R,\qquad
\sum_i p_i r_i=1.
\tag{3.12}
\]
For completeness, if $\ell=\min_i r_i$, $w=\max_i r_i$, and
$q=w/\ell$, the inequality $(r_i-\ell)(w-r_i)\ge0$ yields
\[
\sum_i p_i(r_i-1)^2\le(w-1)(1-\ell)
\le\frac{(q-1)^2}{4q}\le\sinh^2(R/2).
\tag{3.13}
\]
The middle inequality maximizes
$(q\ell-1)(1-\ell)$ over $\ell$; the last uses $q\le e^R$.
Here $\sinh t=(e^t-e^{-t})/2$. Let $p_{\max}=\max_i p_i$.
It follows that
\[
\|p^0-p\|_2^2
\le p_{\max}\sinh^2(R/2),\qquad
p_{\max}\le\frac1n+\sqrt{(1-1/n)d}.
\tag{3.14}
\]
For the second bound, if the largest deviation from $1/n$ is $a$,
the remaining deviations sum to $-a$ and their squares sum to at
least $a^2/(n-1)$.

\section{The lower bound}

The root comparison in Section 3 controls dispersion in terms of the
range $R$ of the other coordinates. The uniform factors now bound that
range by the capacity cost $F$. Combining the two estimates gives a
bound that holds before taking the infimum in (3.6).

\subsection{The cost of changing the other coordinates}

Continue with $2\le k<n$ and the notation of Section 3. Define
\[
G(z)=n\log\left(\frac{\sum_i z_i}{n}\right)-\sum_i\log z_i.
\]
Keeping the uniform factor in (3.2), rather than replacing it by its
geometric mean, gives
\[
\frac{P(z)}{\prod_i z_i}\ge
\left[\frac{(\sum_i z_i/n)^n}{\prod_i z_i}\right]^{m/n}.
\]
At $z_j=t_*(x)$ this says
\[
F\ge\frac mn G(z).
\tag{4.1}
\]
We claim that $G(z)\ge2\log\cosh(R/2)$, where
$\cosh t=(e^t+e^{-t})/2$. Choose two of the coordinates $x_h$ having
ratio $r=v/u$ and scale all coordinates so that these two have
arithmetic mean one. Their product is $4r/(1+r)^2$. Let $w>0$ be the
arithmetic mean of the remaining $n-2$ coordinates of the scaled $z$,
including the coordinate indexed by $j$ (which was $t_*(x)$ before
scaling). Their product is at most $w^{n-2}$. Weighted
arithmetic-geometric mean gives
\[
\left(\frac{2+(n-2)w}{n}\right)^n\ge w^{n-2}.
\]
Since $G$ is unchanged by a common scaling, we obtain
\[
G(z)\ge\log\frac{(1+r)^2}{4r}
=2\log\cosh(R/2).
\tag{4.2}
\]
This argument also covers $R=0$, by choosing any two of the other
coordinates. Consequently
$\sinh^2(R/2)\le e^{nF/m}-1$. The triangle inequality and (3.14)
now yield
\[
\sqrt{d_0}\le\sqrt d+
\sqrt{p_{\max}\bigl(e^{nF/m}-1\bigr)}.
\tag{4.3}
\]
The estimate allows $d$ to vanish away from $\mathbf1$; the cost $F$
then accounts for the displacement.

\subsection{A pointwise capacity bound}

\begin{proposition}
For every positive $A\in\Omega_n$, every
$2\le k<n$, every column $j$, and every $x>0$,
\[
F_j(x)+\frac12d_j(x)\ge\frac7{12n}d_j(\mathbf1).
\tag{4.4}
\]
\end{proposition}

\begin{proof}
If $d_0=0$, the conclusion follows from $F,d\ge0$.
Suppose $d_0>0$ and, seeking a contradiction, assume
$F+d/2\le Bd_0/n$, where $B=7/12$. Set
\[
s=\sqrt{d/d_0},\qquad \eta=F/d_0.
\]
Then
\[
\eta+\frac{s^2}{2}\le\frac Bn,\qquad
0\le s\le\sqrt{\frac7{6n}}<1,\qquad
0\le\frac{nF}{m}\le B.
\]
For $0\le y\le7/12$, the exponential series gives
\[
e^y-1\le y+\frac{y^2}{2(1-y/3)}\le\frac{11}{8}y.
\tag{4.5}
\]
Indeed, $\ell!\ge2\cdot3^{\ell-2}$ for $\ell\ge2$, and the middle
expression divided by $y$ is at most $79/58<11/8$.
By (3.14) and $d_0\le1-1/n$,
$np_{\max}\le1+(n-1)s$. Since $m\ge1$, (4.5) and the preceding
bounds give
\[
\begin{aligned}
\frac{p_{\max}(e^{nF/m}-1)}{d_0}
&\le\frac{11}{8}(np_{\max})\eta\\
&\le\frac{11}{8}(1+(n-1)s)
\left(\frac Bn-\frac{s^2}{2}\right).
\end{aligned}
\]
Dividing (4.3) by $\sqrt{d_0}$ and using this bound gives
\[
1\le s+
\sqrt{\frac{11}{8}\bigl(1+(n-1)s\bigr)
\left(\frac7{12n}-\frac{s^2}{2}\right)}.
\tag{4.6}
\]
For fixed $0\le s<1$, the expression under the square root, before
its factor $11/8$, equals
\[
Bs+\frac{B(1-s)}n-\frac{s^2(1-s)}2-\frac{ns^3}{2}.
\]
It decreases as $n$ increases and hence is at most its value at $n=3$.
However,
\[
\begin{aligned}
\Phi(s)
&=(1-s)^2-\frac{11}{8}(1+2s)
\left(\frac7{36}-\frac{s^2}{2}\right)\\
&=\frac{211}{288}-\frac{365}{144}s
+\frac{27}{16}s^2+\frac{11}{8}s^3>0
\qquad(s\ge0).
\end{aligned}
\tag{4.7}
\]
To check positivity entirely with rational constants, put $w=s-1/2$.
Since $w\ge-1/2$,
\[
\begin{aligned}
\Phi(s)
&=\frac{17}{288}+\frac{53}{288}w
+\left(\frac{15}{4}+\frac{11}{8}w\right)w^2\\
&\ge\frac{17}{288}+\frac{53}{288}w+\frac{49}{16}w^2\\
&\ge\frac{57167}{1016064}>0.
\end{aligned}
\tag{4.8}
\]
The last inequality minimizes the quadratic. In the range of $s$
under consideration, $1-s>0$ and the square root in (4.6) is defined.
Equations (4.7)--(4.8) make that square root strictly less than $1-s$,
contradicting (4.6). This proves (4.4).
\end{proof}

Taking the infimum in (4.4) gives
$M_j\ge7d_j(\mathbf1)/(12n)$. By (3.7), some column satisfies
$d_j(\mathbf1)\ge\Delta_{n,k}(A)/n$. Therefore (3.8) proves
\[
\frac{\sigma_k(A)}{S_{n,k}}
\ge\exp\!\left(\frac7{12n^2}\Delta_{n,k}(A)\right)
\qquad(2\le k<n).
\tag{4.9}
\]
\subsection{Permanent order and the boundary}

When $k=n$, the uniform factor is absent. In this case
$P(z)=\prod_i(Az)_i$ is a product of row forms, and a direct
one-column argument is available. This estimate is implicit in the
proof of Laurent and Schrijver \cite[proof of Corollary~1d, equation~(39)]{ref3}.

Fix $j$, put $a_i=a_{ij}$ and
$L_i(x)=\sum_{h\ne j}a_{ih}x_h$. Differentiating at $z_j=0$ gives
\[
q_j(x)=\sum_i a_i\prod_{\ell\ne i}L_\ell(x)
\ge\prod_i L_i(x)^{1-a_i}.
\]
For each row, its remaining sum is $1-a_i$, so a second weighted
arithmetic-geometric mean inequality gives
\[
L_i(x)^{1-a_i}\ge
(1-a_i)^{1-a_i}\prod_{h\ne j}x_h^{a_{ih}}.
\]
Multiplying and using the remaining column sums proves
$\operatorname{Cap}(q_j)\ge\prod_i(1-a_i)^{1-a_i}$.
Proposition 2.1 and $\gamma_{n-1}g(n)=\gamma_n$ imply
\[
\log\frac{\operatorname{per}A}{\gamma_n}
\ge\sum_i f(a_i)-nf(1/n)
\ge\frac12\sum_i(a_i-1/n)^2.
\tag{4.10}
\]
The final inequality follows from (2.8), since $\sum_i a_i=1$ and
every power-sum difference of degree at least two is nonnegative;
the quadratic difference is $\sum_i(a_i-1/n)^2$.
Choosing a column with squared deviation at least
$\|A-J_n\|_F^2/n$ gives
\[
\frac{\operatorname{per}A}{\gamma_n}
\ge\exp\!\left(\frac1{2n}\|A-J_n\|_F^2\right).
\tag{4.11}
\]
Here $1/(2n)\ge7/(12n^2)$ for $n\ge2$, while
$S_{n,n}=\gamma_n$ and $\alpha_{n,n}=1$. Thus (4.11) proves the
lower estimate in Theorem 1.2 at $k=n$.

For an arbitrary nonnegative $A\in\Omega_n$, apply the lower estimate
to $A_\varepsilon=(1-\varepsilon)A+\varepsilon J_n$,
$0<\varepsilon<1$. Its entries are positive, and
$A_\varepsilon-J_n=(1-\varepsilon)(A-J_n)$. Letting
$\varepsilon\downarrow0$ proves the same non-strict estimate for $A$
by continuity of the subpermanent sums and the norm. The strict
transform comparison will follow from the positive coefficient in
(1.7), so it requires no passage of a strict inequality through a limit.

\section{A tensor estimate for centered subpermanents}

A real $n\times n$ matrix has \textbf{zero margins} if every row and column
sum is zero. Write
$\|X\|_{2\to2}=\sup_{v\ne0}\|Xv\|_2/\|v\|_2$,
$Q=I_n-J_n$, and $q_{n,r}=\sigma_r(Q)$.
The centered subpermanent estimate is \cite[Lemma~3.1]{ref4}, and
$q_{n,r}\ge0$ follows from \cite[equation~(3.5)]{ref4}.

\begin{lemma}
For $n\ge2$, if $X$ has zero margins and
$\|X\|_{2\to2}\le1$, then for $2\le r\le n$,
\[
q_{n,r}\ge0,\qquad
|\sigma_r(X)|\le\frac{q_{n,r}}{n-1}\|X\|_F^2.
\tag{5.1}
\]
\end{lemma}

For $A\in\Omega_n$ and $v\in\mathbb R^n$, weighted
Cauchy--Schwarz in each row gives
\[
\sum_i\left(\sum_j a_{ij}v_j\right)^2
\le\sum_{i,j}a_{ij}v_j^2=\sum_jv_j^2.
\tag{5.2}
\]
Therefore $\|A\|_{2\to2}\le1$. The row and column sums give
$A-J_n=QAQ$, so $X=A-J_n$ has zero margins and
$\|X\|_{2\to2}\le1$. Lemma 5.1 applies to every such $A$, including
those with zero entries.

\section{The upper bound and completion of the proof}

\subsection{Expanding the transform}

For $0\le r\le k$, put
\[
c_{n,k,r}=(k-r)!\binom{n-r}{k-r}^{\!2}n^{-(k-r)}.
\]
For every real $t$ and every $n\times n$ matrix $X$,
\[
\sigma_k(J_n+tX)=
\sum_{r=0}^k c_{n,k,r}t^r\sigma_r(X).
\tag{6.1}
\]
This identity is also a specialization of Kopotun's Lemma B
\cite[equation~(26)]{ref1}; we include the counting argument for completeness.
To verify the multiplicity, choose the $r$ entries from $X$ in a
partial matching, meaning a collection of positions with distinct row
indices and distinct column indices. Its rows and columns can be extended to $k$ rows
and columns in $\binom{n-r}{k-r}^2$ ways, and the remaining
$k-r$ rows can be matched in $(k-r)!$ ways. Each entry supplied by
$J_n$ contributes $1/n$.

Set $\rho=1/(n+1)$ and $X=A-J_n$. Since $\sigma_1(X)=0$ and
$c_{n,k,0}=S_{n,k}$, Lemma 5.1 gives
\[
\sigma_k(\tau_n(A))
\le S_{n,k}+U_{n,k}\|X\|_F^2,
\qquad
U_{n,k}=\frac1{n-1}\sum_{r=2}^k
c_{n,k,r}\rho^r q_{n,r}.
\tag{6.2}
\]
All summands defining $U_{n,k}$ are nonnegative. Define the falling
factorial by $(a)_r=a(a-1)\cdots(a-r+1)$ for $r\ge1$, and
$(a)_0=1$. Direct cancellation gives
\[
\frac{c_{n,k,r}}{S_{n,k}}
=\frac{n^r(k)_r}{(n)_r^2}.
\tag{6.3}
\]
For each $r\ge2$, division by
$\alpha_{n,k}=(k)_2/(n)_2$ leaves a positive factor independent of
$k$ times $(k-2)_{r-2}$. This is nondecreasing for integers
$k\ge r$. Increasing $k$ also introduces only nonnegative summands
in (6.2). Consequently
\[
\frac{U_{n,k}}{S_{n,k}\alpha_{n,k}}
\le\frac{U_{n,n}}{S_{n,n}}.
\tag{6.4}
\]
At $k=n$, (6.1) with $X=Q$ identifies the right-hand side as
\[
\frac1{n-1}\left(
\frac{\operatorname{per}(J_n+\rho Q)}{\gamma_n}-1\right).
\tag{6.5}
\]
Now $J_n+\rho Q=(I_n+\mathbf1\mathbf1^{\mathsf T})/(n+1)$.
Expanding the permanent according to the identity entries selected
gives
\[
\operatorname{per}(I_n+\mathbf1\mathbf1^{\mathsf T})
=\sum_{r=0}^n\binom nr(n-r)!
=n!\sum_{r=0}^n\frac1{r!}.
\tag{6.6}
\]
Thus (6.5) equals $b_n$. Combining (6.2)--(6.6) proves the upper
estimate in Theorem 1.2. It also shows $b_n>0$: the $r=2$ summand of
$U_{n,n}$ in (6.2) is positive, since $q_{n,2}=(n-1)/2$. This last identity
follows from
$2\sigma_2(X)=\sum_{i\ne j,\ h\ne\ell}x_{ih}x_{j\ell}
=\sum_{i,h}x_{ih}^2$ for any zero-margin $X$: inclusion-exclusion
eliminates the total sum and the terms with equal rows or equal columns.
Apply this to $Q$, whose squared Frobenius norm is $n-1$.

\subsection{Separating the constants}

It remains to prove $n^2b_n<7/12$. Direct evaluation for $n=2,3,4$
gives, respectively,
\[
n^2b_n=\frac49,\qquad \frac9{16},\qquad \frac{656}{1125},
\tag{6.7}
\]
each strictly less than $7/12$.

For $n\ge5$, the alternating expansion of $\log(1+1/n)$ and
$\sum_{r=0}^n1/r!<e$ give
\[
\left(\frac n{n+1}\right)^n\sum_{r=0}^n\frac1{r!}
<e^{y_n},\qquad
y_n=\frac1{2n}-\frac1{3n^2}+\frac1{4n^3}.
\tag{6.8}
\]
Indeed, $1-n\log(1+1/n)<y_n$. Also $0<y_n<1$.
Since $r!\ge2^{r-1}$ for $r\ge1$, summing the exponential series
gives
\[
e^y-1\le\frac{y}{1-y/2}\qquad(0\le y<2).
\tag{6.9}
\]
It suffices to show
$y_n/(1-y_n/2)<7(n-1)/(12n^2)$. Clearing positive denominators,
this is equivalent to
\[
24n^4-114n^3-2n^2-49n+21>0.
\tag{6.10}
\]
Writing $n=5+t$, the polynomial in (6.10) is
\[
476+3381t+1888t^2+366t^3+24t^4,
\]
which is positive for $t\ge0$. Equations (6.7)--(6.10) prove
$b_n<C_n$ for every $n\ge2$. Together with Section 4 and the upper
bound, this completes Theorem 1.2.

\subsection{Equality and the quantitative gap}

\begin{proof}[Proof of Theorem~1.1]
Subtract the estimates of Theorem 1.2 and
use $e^u\ge1+u$ for $u\ge0$ to obtain (1.7).
Since $S_{n,k}>0$, $\alpha_{n,k}>0$, and $C_n-b_n>0$, that
inequality is strict whenever $A\ne J_n$. At $A=J_n$ the transform
fixes $A$, giving equality. Thus Theorem 1.1 holds in every stated
order, including all support boundaries.
\end{proof}

\clearpage
\section*{Acknowledgments}

The proof of this conjecture was carried out by GPT-5.6-sol, GPT-6 Astra,
Claude Fable 5, and Claude Fable 5.1, under the guidance of the author. The author has reviewed the
resulting proof arguments. Responsibility for the final text rests with the
author.


\begin{thebibliography}{10}
\small

\bibitem{ref1}
K. A. Kopotun, ``A note on the convexity of the sum of subpermanents,''
   \emph{Linear Algebra and its Applications} \textbf{245} (1996), 157--169.
   \href{https://doi.org/10.1016/0024-3795(94)00228-2}{doi:10.1016/0024-3795(94)00228-2}.

\bibitem{ref2}
L. Gurvits, ``Van der Waerden/Schrijver-Valiant like conjectures and stable
   (aka hyperbolic) homogeneous polynomials: One theorem for all,''
   \emph{Electronic Journal of Combinatorics} \textbf{15} (2008), Research Paper 66.
   \href{https://arxiv.org/abs/0711.3496}{arXiv:0711.3496}.

\bibitem{ref3}
M. Laurent and A. Schrijver, ``On Leonid Gurvits's proof for permanents,''
   \emph{American Mathematical Monthly} \textbf{117} (2010), 903--911.
   \href{https://doi.org/10.4169/000298910X523380}{doi:10.4169/000298910X523380}.

\bibitem{ref4}
Y. Lavi, ``The Marcus-Minc Transform Inequality,'' preprint (2026).
   \href{https://arxiv.org/abs/2609.29262v1}{arXiv:2609.29262v1}.

\bibitem{ref5}
Y. Lavi, ``The Wang Transform Inequality,'' preprint (2026).
   \href{https://arxiv.org/abs/2609.31794v1}{arXiv:2609.31794v1}.

\bibitem{ref6}
E. T. H. Wang, ``On a conjecture of M. Marcus and H. Minc,''
   \emph{Linear and Multilinear Algebra} \textbf{5} (1977), 145--148.
   \href{https://doi.org/10.1080/03081087708817189}{doi:10.1080/03081087708817189}.

\bibitem{ref7}
D. K. Chang, ``Minimum and maximum permanents of certain doubly
   stochastic matrices,'' \emph{Linear and Multilinear Algebra} \textbf{24} (1988),
   39--44.
   \href{https://doi.org/10.1080/03081088808817895}{doi:10.1080/03081088808817895}.

\bibitem{ref8}
I. M. Wanless, ``The Holens--{\DJ}okovi\'c conjecture on permanents fails!''
   \emph{Linear Algebra and its Applications} \textbf{286} (1999), 273--285.
   \href{https://doi.org/10.1016/S0024-3795(98)10177-5}{doi:10.1016/S0024-3795(98)10177-5}.

\bibitem{ref9}
S. Friedland, ``A proof of a generalized van der Waerden conjecture on
   permanents,'' \emph{Linear and Multilinear Algebra} \textbf{11} (1982), 107--120.
   \href{https://doi.org/10.1080/03081088208817436}{doi:10.1080/03081088208817436}.

\bibitem{ref10}
S. Friedland and L. Gurvits, ``Generalized Friedland--Tverberg inequality:
    applications and extensions,'' \href{https://arxiv.org/abs/math/0603410v2}{arXiv:math/0603410v2}
    (2006). Shorter published version: ``Lower Bounds for Partial Matchings
    in Regular Bipartite Graphs and Applications to the Monomer--Dimer
    Entropy,'' \emph{Combinatorics, Probability and Computing} \textbf{17} (2008),
    347--361. \href{https://doi.org/10.1017/S0963548307008747}{doi:10.1017/S0963548307008747}.

\end{thebibliography}
\end{document}